\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},
colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Logarithmic-round sampling from masked predictions},
pdfsubject={Parallel algorithms, generative modeling and probability}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\KL}{D_{\rm KL}}
\newcommand{\TV}{d_{\rm TV}}
\newcommand{\Bern}{\operatorname{Bern}}
\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\kl}{\operatorname{kl}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\miss}{\mathfrak d}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\scshape Generative modeling \quad $\cdot$ \quad 1 January 2027}\par
\vspace{13pt}
{\LARGE\bfseries Logarithmic-round sampling\\[4pt] from masked predictions\par}
\vspace{.65em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\end{center}

\begin{abstract}
Consider a model that predicts one token given an arbitrary subset of the others. We give a parallel sampler for distributions on $n$ tokens. For each split in a balanced binary tree, form the probability matrix of the two children, marginalizing everything outside the split. If these matrices have rank at most $r$, the sampler uses $O(\log n)$ adaptive rounds and polynomially many queries in $n,r,1/\epsilon$ to achieve total variation error $\epsilon$. It needs the tree and a bound on $r$, without access to factors, samples, or lower bounds on positive probabilities. The analysis also gives a guarantee in terms of average prediction loss on genuine contexts. At a merge, each right fragment chooses a left index by its conditional likelihood. We keep one representative per occupied index. A coupling controls the fraction of corrupted entries relative to an independent pool. This lets a single batch of likelihood evaluations serve many outputs through successive levels. For comparison, a sampler that commits each batch by independent draws from the exact conditional marginals can need $\Omega(\sqrt n)$ rounds at rank two, even with an adaptive hidden random schedule. We also give a polynomial separation with every single-token probability bounded away from zero and one. For a separate matching problem with independent pools, the asymptotic log pool size per copy is mutual information. The sufficient exact-oracle query bound has an exponent of about $15.34$ in $n$ for a balanced tree. In a 64-token test, sampling jointly from all candidate pairs achieves lower error with fewer queries than retaining distinct addresses. The separation concerns the operations allowed to a decoder.
\end{abstract}

\section{Introduction}
Suppose one forward pass of a masked predictor can score many possible contexts at once. A familiar decoder picks positions and fills them independently. If two positions have strongly correlated answers, a bad parallel decision can be irreversible. In this paper the decoder uses predictions to decide \emph{which already sampled fragments belong together}. Until the last merge, no token has been committed to the final sequence.

Consider two lists of candidate halves of a sentence. A particular right half $y$ asks how likely it would be given each left half $x_i$. These likelihoods can be evaluated in parallel. The decoder draws an index $i$ with probabilities proportional to the likelihoods. Different right halves can choose the same index. If we keep every pair, the same realization of a high-entropy left half can be copied into many outputs. We instead retain at most one pair per left index and reserve room for a smaller output pool.

This procedure has a precise ideal comparison. Generate a list of independent left halves. Draw a uniform address for each right half, then sample its continuation from the true conditional distribution. After removing repeated addresses, the retained pairs are independent joint samples. The actual decoder runs the inference in the opposite direction, starting from proposed right halves. A soft-covering bound for the random list controls the cost of reversing this experiment. The important point is how to measure that cost. Requiring an entire intermediate list to agree with a fresh independent list would waste the statistical gain. We charge the fraction of changed entries and show that removing duplicate addresses is stable for that loss.

\paragraph{Why rank enters.}
The ratio $P(x,y)/(P_X(x)P_Y(y))$ may be arbitrarily large, even at rank two. Its \emph{second moment under the product law} is at most the ordinary rank of the joint matrix. Hence the random mixture of continuations from $N$ left halves has expected total variation error at most $\sqrt{r/N}/2$. We use only this average approximation property. There is no need to recover a low-rank representation of the model. The procedure applies to a hidden Markov process of polynomial state dimension and, more generally, whenever the same bound holds at the specified cuts.

\paragraph{What the result does and does not measure.}
The algorithm trades parallel queries for adaptive rounds. It evaluates many artificial completions. We account for those queries. The theorem supplies neither a practical work bound for long text nor evidence that a particular pretrained model satisfies the rank hypothesis. The difference in allowed operations is essential to the separation. A decoder that commits independent tokens may use a highly adaptive schedule, but its commits are constrained. Our decoder can discard samples and condition its matching decisions on whole proposed fragments. Section~\ref{sec:sixtyfour} compares this freedom with the choice of resampling rule. On eight sparse blocks the best independent commitments in six rounds have TV error $.25972$. We estimate $.07142$ for distinct retention and $.00424$ for a joint pair sampler at similar query cost to retention. Given the block boundaries, unrestricted prefix queries can even sample this example exactly in one round.

\section{Model and main result}\label{sec:model}
Let $P$ be a distribution on $\mathcal X^n$ for a finite vocabulary $\mathcal X$. A query $(i,S,z)$, $i\notin S$, returns a probability vector $q_i(\cdot\mid z_S)$ for token $i$. The table of answers is fixed. In the exact case it agrees with $P$ whenever $P(X_S=z_S)>0$. At a null context any probability vector is allowed. A round submits a list of queries chosen before any answer in that round is seen. We measure the number of rounds, the number of such single-site queries, and total variation of the final output law including all sampler randomness. Local operations are counted separately. An oracle that returns all masked coordinates in one call suffices.

Fix a rooted binary tree with the $n$ positions as its leaves and height $h$, measured in edges. For each internal vertex $v$, write $X$ and $Y$ for the subvectors indexed by its left and right children. All probabilities in the following definition refer to the \emph{unconditional subtree marginal} $P_v$ of $(X,Y)$. In particular, tokens outside $v$ are masked. Write $p$ and $q$ for the two child marginals locally, and $K_x=P(Y\in\cdot\mid X=x)$. Define
\begin{equation}\label{eq:cost}
  R_v=\sum_{x,y:p(x)q(y)>0}\frac{P_v(x,y)^2}{p(x)q(y)}
       =1+\chi^2(P_v\|p\otimes q),\qquad R=\max_v R_v .
\end{equation}
We require no parameterization of the conditional distribution. For each vertex choose a fixed ordering $j_1,\ldots,j_s$ of the right positions. Form the normalized kernel
\begin{equation}\label{eq:score}
   B_x(y)=\prod_{\ell=1}^s q_{j_\ell}(y_{j_\ell}\mid x,y_{j_1},\ldots,y_{j_{\ell-1}}).
\end{equation}
Here the arguments designate the indicated coordinates and their values. Every factor can be queried simultaneously once the proposed pair $(x,y)$ is known. It is important that $B_x$ be a probability distribution even if $p(x)=0$. This follows by summing the product backwards. If the oracle is exact, $B_x=K_x$ for every $x$ of positive probability, since the first infeasible token in a continuation has probability zero.

Denote the error at an internal vertex by $e_v=\E_{x\sim p}\TV(K_x,B_x)$. For leaf $i$, let $e_i$ be the TV error of the unconditional prediction. Write $e_{\rm int}$ and $e_{\rm leaf}$ for the respective maxima. Define $\TV(P,Q)=\frac12\|P-Q\|_1$.

\begin{theorem}[Parallel sampling by likelihood matching]\label{thm:main}
Let $n\ge2$. For every positive integer $k$ there is a sampler, using only the tree and the predictions, whose output law $\widehat P$ satisfies
\begin{equation}\label{eq:main}
 \TV(\widehat P,P)\le
  12^h e_{\rm leaf}+
  \frac{12^h-1}{11}\left(8e_{\rm int}+4\sqrt{R/k}\right).
\end{equation}
It uses at most $h+1$ rounds and $n+\tfrac43 n(4^h-1)k^2$ single-site queries. With exact predictions the TV error is at most $\epsilon$ if we take
\[
 k=\left\lceil \frac{8R}{\epsilon^2}
               \left(\sum_{d=0}^{h-1}(6\sqrt2)^d\right)^2\right\rceil .
\]
Any upper bound on $R$ may be used to size the pools. For $h=\lceil\log_2 n\rceil$ and $0<\epsilon\le1$ the resulting query bound is $O(n^\alpha R^2/\epsilon^4)$ with $\alpha=1+\log_2(4\cdot72^2)\simeq15.34$.
\end{theorem}

\begin{corollary}[Ordinary and approximate rank]\label{cor:rank}
If every sibling matrix $(P_v(x,y))_{x,y}$ has real rank at most $r$, then $R\le r$. In particular this holds if the positions are ordered, every prefix--suffix probability matrix has rank at most $r$, and all subtrees are intervals in this order. For $h=O(\log n)$, the exact-oracle complexity in Theorem~\ref{thm:main} is polynomial in $n,r,1/\epsilon$. If instead each $P_v$ lies within $\beta$ in TV of a probability matrix of rank at most $r$, one may replace $4\sqrt{R/k}$ in \eqref{eq:main} by $4\sqrt{r/k}+16\beta$.
\end{corollary}

\begin{proof}[Proof of the exact rank assertion]
Delete zero rows and columns. The matrix $D_p^{-1/2}P_vD_q^{-1/2}$, with diagonal marginal matrices $D_p,D_q$, has squared Frobenius norm $R_v$. Its operator norm is one by Cauchy--Schwarz applied to $\E[f(X)g(Y)]$, with equality for constant functions. Its number of nonzero singular values is the ordinary rank. This is the standard normalized spectrum of a joint law \cite{pic}. For an interval split, summing out the coordinates on the far left and far right of the corresponding prefix cut is multiplication by two fixed matrices. This cannot raise rank. The approximate assertion is proved in Section~\ref{sec:cover}.
\end{proof}

For example an $r$-state hidden Markov model has the required prefix rank by conditioning on the state at the cut. A tensor train \cite{tt} of bond dimension $r$ gives the same matrix factorization at each cut. The rank here concerns probabilities. A bound on the rank of a logit matrix need not bound the rank after exponentiation. Low sibling rank also has a different meaning from a small number of model parameters.

\paragraph{Average prediction errors suffice.}
Define a loss for each internal node,
\begin{equation}\label{eq:loss}
  \mathcal L_v=\sum_{\ell=1}^s \E_{P_v}
   \KL\big(P(X_{j_\ell}\in\cdot\mid X,Y_{<\ell})
              \,\|\, q_{j_\ell}(\cdot\mid X,Y_{<\ell})\big),
\end{equation}
where $X_{j_\ell}$ denotes the full sequence coordinate at $j_\ell$ and $Y_{<\ell}$ the preceding right coordinates. The chain rule and Pinsker give $e_v\le\sqrt{\mathcal L_v/2}$. For leaves use the analogous unconditional loss. These are excess log losses on real contexts from the target. They refer to the particular masks used by the tree. The bound makes no demand for calibration on every possible artificial context. Alternatively, uniform single-token TV error $\eta$ on supported contexts gives $e_v\le s\eta$ by sequential coupling. Neither conversion requires a lower bound on a nonzero probability.

\paragraph{Two resources that can differ.}
Suppose $P(0,0)=1-\alpha$ and $P(1,1)=\alpha$ for a binary pair. The maximum joint-to-product ratio is at least $1/\alpha$, while $R_v=2$ for all $0<\alpha<1$. At the other extreme, for $X=Y$ uniform on $d$ symbols, an empirical mixture from $N$ left draws misses all but at most $N$ symbols. Its TV error is at least $1-N/d$. An average bound still has to account for the number of distinguishable continuations.

\section{The decoder}\label{sec:algorithm}
A node at depth $d$ from the root supplies $2^d k$ fragments. Each leaf samples independently from its unconditional prediction. Nodes above the leaves merge their children as soon as both are ready. Nodes at the same height above the leaves can operate in parallel. A merge receives lists $x'_1,\ldots,x'_N$ and $y'_1,\ldots,y'_N$. A repeated value at two different indices counts as two entries.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.48cm,font=\small]
\node[text=navy] at (0,6.45){left index};
\node[text=navy] at (4,6.45){right proposal};
\node[text=navy] at (8.9,6.45){retained pair};
\foreach \i in {1,...,6} {
  \node[draw=navy!60,fill=navy!4,minimum width=10mm,inner sep=1.2pt] at (0,6-\i){$x_{\i}$};
  \node[draw=graytext!60,minimum width=10mm,inner sep=1.2pt] at (4,6-\i){$y_{\i}$};
}
\foreach \i/\j in {1/1,2/3,3/6,4/2,5/3,6/6}{
 \draw[graytext!60] (3.48,6-\i) -- (.52,6-\j);
}
\foreach \i/\j/\p in {1/1/5,4/2/2.5,5/3/0}{
 \draw[pine,very thick,->] (3.48,6-\i) -- (.52,6-\j);
 \node[draw=pine,fill=pine!5,inner sep=3pt] at (8.9,\p){$(x_{\j},y_{\i})$};
}
\node[align=center,text=graytext,font=\footnotesize] at (6.4,2.55){one per\\address};
\end{tikzpicture}
\caption{A possible merge of pools of six. Each right proposal chooses one left index. Four indices are occupied. Three distinct occupied indices are kept, with one representative per index. The matching operates on indices, so equal token strings do not require special treatment.}\label{fig:merge}
\end{figure}

\begin{enumerate}
\item Evaluate the matrix $B_{x'_i}(y'_j)$ by \eqref{eq:score} in one batch. Independently for each right proposal $j$, choose a left address $I_j$ with probability
\begin{equation}\label{eq:label}
     \Pp(I_j=i\mid x',y')=\frac{B_{x'_i}(y'_j)}
                    {\sum_{a=1}^N B_{x'_a}(y'_j)} .
\end{equation}
Use a uniform address if all weights vanish.
\item For each occupied address keep the first proposal in an independent uniform random ordering of the proposals. Order addresses by another independent uniform permutation. Keep the first $N/2$ occupied addresses in this order, or all of them if fewer are available.
\item Form the paired fragments at the retained indices. Fill any shortage with copies of a fixed valid string of the required length, which may have zero target probability. Uniformly shuffle the $N/2$ outputs.
\end{enumerate}
At the root, return one entry drawn uniformly at random. We analyze the fixed-string padding rule. The choice of string is immaterial for the upper bound.

\paragraph{Cost.}
Each leaf requires one unconditional query. At depth $d$ every merge evaluates $N^2=4^{d+1}k^2$ pair scores at a cost of one query per right token per pair. The right lengths sum to at most $n$ at any depth. Hence the query count is at most $n+n k^2\sum_{d=0}^{h-1}4^{d+1}=n+\tfrac43 n(4^h-1)k^2$. Given the answers, products, sums, sampling from prefix sums, grouping and sorting admit parallel implementations by standard reductions and sorting networks. The theorem counts oracle rounds and uses exact probability arithmetic. A direct serial implementation has local work polynomial in $n,2^h,k,|\mathcal X|$ under unit-cost real arithmetic. In numerical work log likelihoods and a log-sum-exp normalization avoid underflow. No inversion of a probability matrix is required.

\section{An invariant for reusing fragments}\label{sec:coupling}
For a random list $A=(A_1,\ldots,A_N)$ and a probability law $p$, define
\[
 \miss(A,p)=
 \inf_{\substack{(A,U)\ \mathrm{coupled}\\U\sim p^{\otimes N}}}
       \E\frac1N\sum_{i=1}^N\ind\{A_i\ne U_i\}.
\]
This is the optimal transport cost to an iid list with normalized Hamming distance. All spaces are finite. In particular a uniform entry has TV error at most $\miss$. By sampling $a$ distinct list positions uniformly and independently of the list, the joint TV error relative to $a$ independent samples is at most $a\miss$. This follows by using the same positions in the coupling and taking a union bound.

\subsection{How well a random list predicts the next block}\label{sec:cover}
For $X_1,\ldots,X_N\sim p$ iid define
\[
       \Delta_N(P_v)=\E\TV\Big(\frac1N\sum_i K_{X_i},q\Big).
\]
The kernel in this definition is the true conditional. A list of left values and their random mixture of continuations are a random codebook and its induced output law in information-theoretic terminology \cite{cuff,song}.

\begin{lemma}[Covering by a random list]\label{lem:soft}
For every finite joint law, $\Delta_N(P_v)\le\tfrac12\sqrt{(R_v-1)/N}$. If $\TV(P_v,Q)\le\beta$ for a probability matrix $Q$ of rank at most $r$, then
\[
             \Delta_N(P_v)\le4\beta+\tfrac12\sqrt{(r-1)/N}.
\]
\end{lemma}
\begin{proof}
By Cauchy--Schwarz, TV is at most half the square root of chi-squared divergence. The expected chi-squared divergence of the empirical mixture to $q$ is
\[
       \frac1N\sum_{y:q(y)>0}\frac{\mathrm{Var}_{X\sim p}K_X(y)}{q(y)}
                 =\frac{R_v-1}{N},
\]
by independence and the definition \eqref{eq:cost}. Use Jensen to conclude.

For the second assertion couple the left marginals of $P_v$ and $Q$ maximally, independently for each list index. Write $\bar p,\bar q,\bar K$ for the two marginals and continuation kernel of $Q$, choosing arbitrary conditional distributions on null inputs. The average $\E_p\TV(K_X,\bar K_X)$ is at most $2\beta$ by introducing the intermediate joint $p(x)\bar K_x(y)$ and applying the triangle inequality. The cost of unequal inputs in the coupling is at most another $\beta$. The right marginals differ by at most $\beta$. Apply the first assertion to $Q$ and use the rank bound.
\end{proof}

This argument also works beyond rank assumptions whenever a separate bound on $\Delta_N$ is available. For example, truncate the density ratio $W=P_v/(p\otimes q)$ at threshold $a>0$. Applied to the subprobability kernel with density $W\ind\{W\le a\}$ relative to $q$, the same variance argument costs at most $\tfrac12\sqrt{a/N}$. Restoring the empirical tail and its mean costs at most $P_v(W>a)$ in expected half-$\ell_1$ norm. This gives
\begin{equation}\label{eq:tail}
          \Delta_N(P_v)\le P_v(W>a)+\tfrac12\sqrt{a/N}.
\end{equation}
In particular one can allow rare violations of a likelihood-ratio bound.

\subsection{The reference experiment}
At a merge, take $X_i$ iid from $p$. Independently for each $1\le j\le N$, draw $I_j^*$ uniformly in $[N]$ and then $Y_j^*\sim K_{X_{I_j^*}}$. We will compare lists of \emph{triples} $(I_j^*,X_{I_j^*},Y_j^*)$. Including the actual value of the addressed left fragment matters because equal addresses can point to different values in the two lists.

\begin{lemma}[Reversing the experiment]\label{lem:reverse}
Suppose the input pools $X'$ and $Y'$ are independent of each other and have $\miss$-errors $\delta_L,\delta_R$. Within-pool dependence is arbitrary. The actual and reference lists of triples admit a coupling with expected fraction of unequal triples at most
\[
       \Delta_N(P_v)+2\delta_L+2e_v+\delta_R .
\]
\end{lemma}
\begin{proof}
Couple $X'$ to the ideal iid list $X$, independently of a coupling of $Y'$ to an iid list $Y$ with law $q^{\otimes N}$. Use optimal couplings in both cases. Condition for now only on the two left lists. For one trial let
\[
 J(i,z,y)=N^{-1}\ind\{z=X_i\}K_{X_i}(y),\qquad
 J'(i,z,y)=N^{-1}\ind\{z=X'_i\}B_{X'_i}(y).
\]
The reference triple has law $J$. Given $y$, the posterior of $(i,z)$ under $J'$ is exactly the decoder's rule. Use its default at null $y$. Write $J_Y,J'_Y$ for the respective right marginals. Feeding the posterior a fresh $Y_j\sim q$ gives a law $U$ with $\TV(U,J')=\TV(q,J'_Y)$. Therefore
\[
       \TV(U,J)\le \TV(q,J_Y)+2\TV(J',J).
\]
Also
\[
 \TV(J',J)\le \frac1N\sum_i
     \big[\ind\{X'_i\ne X_i\}+\TV(B_{X_i},K_{X_i})\big].
\]
On averaging, these two displays yield the first three terms. This is the step that avoids controlling errors on arbitrary realized histories of the approximate generator.

Use independent maximal couplings of the two triple laws conditional on $X,X'$. Equivalently, start with $Y$ and fresh independent address uniforms, then generate the reference triples by the conditional couplings. The ideal right list $Y$ is iid conditional on the left lists. Correlation between $Y$ and $Y'$ causes no restriction on this construction. Finally feed $Y'$ through the same address uniforms used with $Y$. The uniforms are independent of both input couplings. Every entry with $Y'_j=Y_j$ is unchanged, costing at most $\delta_R$ more. The reference law given $X$ is unchanged.
\end{proof}

\subsection{Stability under edits}
Use common random priorities for proposals and addresses. View the retained pairs, including padded positions, as a multiset of size $k'=N/2$. Measure disagreement by the minimum number of unmatched entries after permuting one of the two lists.

\begin{lemma}[One representative per address]\label{lem:edit}
Changing one triple changes at most two entries of the retained multiset in this distance. In the reference experiment the retained genuine pairs are iid with law $P_v$ conditional on the addresses and priorities. The expected number of padding entries is at most $\sqrt N$.
\end{lemma}
\begin{proof}
Even in intermediate lists with inconsistent left values at the same address, take the value from the winning triple. Delete the old triple, then insert its replacement. Each of deletion and insertion affects only one address. If its occupancy is unchanged, at most one representative changes. If its occupancy changes, one address can displace or be replaced by at most one other selected address or a padding entry. Thus each operation costs at most one. The same argument and the triangle inequality apply to any number of edits.

In the reference experiment the selected indices depend only on the uniform addresses and independent priorities. Conditional on these, distinct selected indices have independent left values and the selected continuations are independent conditional on those left values. This gives the asserted law. Let $D_N$ be the number of occupied addresses. Its expectation is $N(1-(1-1/N)^N)\ge N/2$. Empty-address indicators have nonpositive pairwise covariance since $(1-2/N)^N\le(1-1/N)^{2N}$. Thus $\mathrm{Var}(D_N)\le N$ and $\E(k'-D_N)_+\le\sqrt N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Replace any padding of the reference list by fresh independent $P_v$ samples. The resulting list before the final shuffle has product law. Match the two multisets as well as possible, break ties deterministically, and apply a common independent uniform permutation of the matched slots. Each marginal shuffle is uniform conditional on the two lists, even when entries repeat. By the last two lemmas the normalized Hamming error of the parent pool satisfies
\begin{align}
 \delta_v
 &\le 4\big(\Delta_N(P_v)+2\delta_L+2e_v+\delta_R\big)+2/\sqrt N
       \label{eq:recur}\\
 &\le 8\delta_L+4\delta_R+8e_v+4\sqrt{R/N} . \nonumber
\end{align}
Subtree pools are independent across siblings because each is computed with disjoint randomness and the oracle is fixed. Each leaf pool can be coupled entrywise at cost $e_i$. Induct upwards using $N\ge k$ and geometric summation. This proves \eqref{eq:main}, and inserting the second assertion of Lemma~\ref{lem:soft} in \eqref{eq:recur} proves the approximate-rank extension. The construction is independent of all couplings used in this proof.

For exact predictions retain the actual input pool size $N=2^{d+1}k$ at depth $d$. At a merge the two child error coefficients sum to $12$, so the sum of products of coefficients along all paths to depth $d$ is at most $12^d$, also on an uneven tree. The leaf errors vanish. Expanding \eqref{eq:recur} thus gives
\[
 \delta_{\rm root}
 \le\sum_{d=0}^{h-1} 12^d\,4\sqrt{\frac R{2^{d+1}k}}
 =2\sqrt{\frac{2R}k}\sum_{d=0}^{h-1}(6\sqrt2)^d .
\]
The stated $k$ makes this at most $\epsilon$ and is $O(72^h R/\epsilon^2)$ for $0<\epsilon\le1$. Substituting in the query count gives the claimed exponent. This refinement reduces the contribution of finite pools. The prediction-error terms in \eqref{eq:main} retain their original amplification.
\end{proof}

\begin{remark}[Why track a pool?]\label{rem:why}
Consider independent $X,Y$ with $X$ uniform on $N^3$ strings. All likelihoods for a given $y$ agree across the left entries. Retaining the first $N/2$ proposals with unrestricted reuse of their addresses gives each pair the correct marginal law. Yet the probability of any repeated left index tends to one by the birthday bound, whereas $N/2$ iid target draws contain a repeated left string with probability $O(1/N)$. The joint TV error tends to one. In the decoder with distinct addresses the ideal experiment here is exact up to padding, whose probability tends to zero by the same occupancy calculation with the strictly positive gap $1-1/e-1/2$. This example isolates a difference in dependence. It gives no general lower bound on the error of one final sample from an alternative recursive scheme.
\end{remark}

\section{The cost of pairing independent pools}\label{sec:cost}
The preceding proof uses an average of squared likelihood ratios. Is that the right quantity for a large block made of repeated copies? We can answer an operational version of this question sharply. It isolates the merge from the rest of the tree.

Let $P$ be a finite joint law with marginals $p,q$. Start from two independent lists of length $N$, iid from $p$ and $q$ respectively. A rule must return $N$ ordered pairs, using each index exactly once on each side. It may know the full joint law. Let $d_N(P)$ be the infimum of $\miss(\cdot,P)$ over these rules, where the target list is iid of length $N$. This criterion is stronger than the TV error of a single uniformly chosen output and weaker than TV error of the entire list. Write $W=P/(p\otimes q)$ on the product support.

\begin{theorem}[Information cost of a full permutation]\label{thm:cost}
For $a>0$,
\begin{equation}\label{eq:budget}
 \E_P(1-N/W)_+\ \le\ d_N(P)\ \le\ \frac1N\sum_{M=1}^N\Delta_M(P)\ \le\ P(W>a)+\sqrt{a/N}.
\end{equation}
For a tensor power $P^{\otimes b}$, let $I=\E_P\log W$ and $V=\mathrm{Var}_P(\log W)$ in natural units. If $V>0$ and list sizes $N_b$ satisfy
\[
        \log N_b=bI+z\sqrt{bV}+o(\sqrt b),
\]
then
\begin{equation}\label{eq:disp}
             d_{N_b}(P^{\otimes b})\ \longrightarrow\ 1-\Phi(z)
\end{equation}
with $\Phi$ the standard normal distribution function. At rates strictly below $I$ the error tends to one, and at rates strictly above $I$ it tends to zero, including when $V=0$.
\end{theorem}

\begin{proof}
The expected number of available edges in a set $E$ is $N^2(p\otimes q)(E)$. Hence a uniformly chosen output has law bounded above by $N(p\otimes q)$ as measures. Test $E=\{W>N\}$ and compare with a uniformly chosen target pair. This gives the lower bound.

Reveal all left entries $X_i$ first. Construct an augmented experiment that reveals the right list one element at a time. When $M$ left indices are still unused, put $Q_M=M^{-1}\sum_{i\ {\rm unused}} K_{X_i}$. Conditional on the left list and all past choices, maximally couple a fresh $Y_j\sim q$ to a value $Y_j^*\sim Q_M$. Draw $I_j$ from the posterior of a uniform unused index given the continuation $Y_j^*$ under the mixture. Remove $I_j$. Compare the actual pair $(X_{I_j},Y_j)$ to $(X_{I_j},Y_j^*)$.

The conditional law of $Y_j$ is always $q$, so the two input lists have exactly the specified joint law. Equivalently, take the given right list and draw the auxiliary quantities from this construction conditional on each new right entry. Marginalizing that entry, the conditional law of $(I_j,Y_j^*)$ is uniform on unused indices followed by the true continuation. Hence in this reference process the address order is a uniform permutation independent of the left values and the reference pairs are iid $P$. In particular the unselected left entries at each step, averaged over the histories, still have iid law $p$. Thus the expected cost at this step is precisely $\Delta_M(P)$. Averaging \eqref{eq:tail} and using $\sum_{M\le N}M^{-1/2}\le2\sqrt N$ proves \eqref{eq:budget}. This construction uses the full law and is sequential. It is separate from the parallel oracle procedure.

For $b$ copies choose $a=N_b e^{-b^{1/4}}$. Restrict the lower bound to $W_b>N_b e^{b^{1/4}}$, where $W_b$ is the product likelihood ratio. Under the target law $\log W_b$ is a sum of $b$ independent copies of $\log W$. The central limit theorem proves \eqref{eq:disp}. The law of large numbers gives the two strict rate statements.
\end{proof}

\paragraph{Why the observed scores do not implement the coupling.}
For an observed continuation $y$, the likelihood matrix supplies the posterior on unused addresses, and another chain of masked queries can score $q(y)$. On the disagreement branch of the maximal coupling, however, the auxiliary continuation has law proportional to $(Q_M-q)_+$ on the entire continuation alphabet. It can take values absent from both lists. The sampled columns alone do not supply that draw. Sequential selection among unused addresses in Section~\ref{sec:experiments} is a different algorithm.

The depletion construction above is shared with two companion studies. The minibatch paper \cite{batch} gives its density form for fresh Gaussian assignments. The universal noise paper \cite{noise} uses the bounded-density case in a coupling subject to validity requirements across target laws. Here the discrete construction serves to identify the full-permutation cost and its second-order transition.

\paragraph{What is being priced.}
The question is suggested by work on asymptotic tensor costs \cite{etg}. Here the admissible operation is to select disjoint pairs from independent marginal samples and the error is a fraction of mismatches. For this operation the first-order logarithmic cost per copy is mutual information. It is additive for independent products and monotone under separate stochastic maps. Ordinary rank gives a ceiling, since $I\le\log \E_P W=\log R_v\le\log\rank(P)$ by Jensen. These numbers can differ substantially. For the rare diagonal example $I$ is the binary entropy of $\alpha$, tending to zero at fixed rank two. This argument is specific to probability laws and to the stated error metric. It makes no claim about arbitrary algebraic tensor conversions.

\paragraph{A distinction from selecting a single edge.}
Liu, Yassaee and Verd\'u \cite[Theorems 4--5]{mutual} analyze selection of a single pair from two lists. With $N^2$ available edges the logarithmic size in that problem is $2\log N$. G\"unl\"u and Bloch \cite{selected} study simulation by one selection from a single list. Second-order soft covering is also classical \cite{soft}. The point of Theorem~\ref{thm:cost} is that a single-list scale, including its Gaussian transition, suffices to realize \emph{all} $N$ target pairs simultaneously in normalized Hamming loss. Neither a full-list TV guarantee nor a new central limit theorem is intended.

\section{A separation from independent token commitments}\label{sec:lower}
We now restrict the decoding rule. In each round a policy chooses a batch of unfilled positions using all previous reveals and any auxiliary randomness. Given the past and the batch, sample the token values independently from their exact true marginals conditional on the revealed values. All sampled values are committed permanently. The policy must fill all coordinates in at most $T$ rounds. It may use complete knowledge of the target in choosing the schedule. We compare the final distribution after averaging over the random schedule. Conditioning on the schedule would reveal extra information and can change the error \cite{li,wu}. At infeasible histories the oracle can be defined arbitrarily.

The restriction on the draws is essential. If a policy could set arbitrary token probabilities using a shared random seed encoding the target sample, it could complete generation in one round. Neither the decoder of Section~\ref{sec:algorithm} nor general samplers with counting access are subject to this commitment constraint.

\subsection{Weak latent signs with uniformly interior predictions}\label{sec:weak}
Let $L$ be an integer, $B=L^2$ and $n=BL$. There are $B$ independent blocks of length $L$. In each block draw one fair hidden sign $H$ and conditional on $H$ draw independent signs with mean $uH$, $u=1/(8\sqrt L)$. Concatenate the blocks in a known order. At every prefix cut at most one block straddles the cut. Conditioning on its sign proves the prefix rank is at most two. Under \emph{every} partial assignment each unfilled token has probability of $+1$ between $1/2-1/(16\sqrt L)$ and $1/2+1/(16\sqrt L)$.

\begin{theorem}[Near-fair binary predictions]\label{thm:weak}
For this family, the TV error of any independent-commitment policy tends to one if $T=o(L)$. More quantitatively, for $1\le T<L$ it is bounded below by
\[
                1-C\exp(-c L^2)-C\left(\frac{T}{L-T}\right)^2
\]
for universal positive constants $c,C$. Consequently the minimum number of rounds for any fixed TV tolerance in $(0,1)$ is $\Theta(L)=\Theta(n^{1/3})$. The exact masked oracle permits $O(\log n)$ rounds with polynomially many queries by Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
In one block let $s$ be the sum of the $k$ revealed signs and $m=L-k$. Put $a=\operatorname{atanh}(u)$. Given the revealed values, the true posterior mean of $H$ is $\tanh(as)$. The conditional expectation of the squared final block sum is
\[
   F_k(s)=s^2+2mu s\tanh(as)+m+m(m-1)u^2 .
\]
These formulas remain valid for the target posterior at each realized history. A schedule depending only on past observations and auxiliary randomness cannot reveal additional information about unrevealed values through its choices. The formula is evaluated on the sampler's partial assignment even when that assignment has a different probability under the sampler.

\paragraph{A drift with a fixed sign.}
Globally $|F'_k(s)|\le C|s|$ and
\[
 F_k''(s)=2+4mua\,\operatorname{sech}^2(as)(1-as\tanh(as))\ge1 .
\]
Indeed $a\le2u$, $L u a\le1/32$ and $|z|\operatorname{sech}^2 z\le1$. Suppose this round reveals $b$ signs in the block. Conditional on the hidden sign their true count of positive signs is binomial with random parameter $p_H=(1+uH)/2$. The independent decoder uses the binomial with the posterior mean parameter. For a convex function $f$, the map $p\mapsto \E f(s+2\Bin(b,p)-b)$ is affine for $b\le1$ and otherwise convex, since its second derivative is $b(b-1)$ times a binomial average of nonnegative second differences. Use this with $f(z)=F_{k+b}(z)-z^2/2$. The quadratic part contributes exactly half the increase in conditional variance under mixing. Thus the predictable decrease of the potential under the decoder is at least
\begin{equation}\label{eq:drift}
                 \tfrac12 b(b-1)u^2\operatorname{sech}^2(as).
\end{equation}
In the true experiment the conditional expectation of the next potential is $F_k(s)$ by iterated expectation.

\paragraph{Keeping the drift visible under adaptive scheduling.}
Preassign independent uniform random variables $U_{j,i}$ for the $i$th sign revealed in block $j$, ordering simultaneous reveals by index. This realizes the decoder by comparing each uniform with its conditional success probability. The entire partial-sum path within a block lies between two walks obtained by thresholding those same uniforms at $(1-u)/2$ and $(1+u)/2$. If $M_j$ denotes the maximum absolute partial sum, Doob's squared maximal inequality on each centered walk, and $Lu=\sqrt L/8$, give $\E M_j^2\le C L$. Moreover there are independent events, one per block, each of probability at least $3/4$, on which both envelope walks stay in $[-C_0\sqrt L,C_0\sqrt L]$ for a universal $C_0$. These events concern the preassigned uniforms alone. With probability at least $1-e^{-cB}$ they hold in at least half the blocks.

On each such block the hyperbolic factor in \eqref{eq:drift} is bounded below by a positive constant. Its batch sizes, with zeros inserted as needed, satisfy $\sum_t b_t(b_t-1)\ge L^2/T-L$ on every path. The sum $D$ of all predictable decreases is therefore at least
\[
              c_1 B (L/T-1)
\]
except with probability $e^{-cB}$. Contributions from the other blocks cannot cancel the decrease.

\paragraph{Fluctuations and a test of the final tokens.}
Let $Z$ be the sum of squared final block sums and $\mu=B F_0(0)$. Under the decoder, $Z-\mu=M-D$, where $M$ is a sum of martingale differences obtained by subtracting the conditional mean after the batch has been chosen. Given the history and the chosen batch, contributions from different blocks are independent. The variance in a block is at most $C b(s^2+b)$ for $b\ge1$. To see this, resample one of the independent signs and use $|F'_{k+b}(z)|\le C|z|$ in the Efron--Stein inequality. The expected squared updated sum is at most $b+(|s|+bu|\tanh(as)|)^2\le b+(1+Lua)^2s^2$. Changing one sign moves that sum by at most two before squaring. Summing over batches gives
\[
 \E M^2\le C\sum_{j=1}^B \E[L M_j^2+L^2]\le C' B L^2 .
\]
Under the target, conditional independence given the sign gives fourth moment $O(L^2)$ for each final block sum by expanding the centered fourth moment and adding the drift of size $Lu$. Consequently $\mathrm{Var}_P Z\le C B L^2$.

Test whether $Z<\mu-c_1 B (L/T-1)/2$. Chebyshev in the two experiments gives the asserted bound because $B=L^2$. This event uses only final tokens. For the upper bound reveal one token per block in every round. The exact conditional law then factorizes across blocks, giving exact sampling in $L$ rounds.
\end{proof}

\subsection{A sharp curve for sparse blocks}\label{sec:hot}
The next example permits a larger separation and an exact limit. It uses the one-hot family of Wen et al. \cite[Theorem 16]{wen}. We analyze the final law under hidden adaptive policies, allow a small perturbation giving full support, and determine the limiting error for each constant fraction of the serial budget.

Now take $L\ge2$, $B=L$ and $n=L^2$. Under $P_0$ every block independently has a single one in a uniform position. Under $P_\gamma$ flip each bit independently with probability $\gamma=L^{-5}$. Both distributions have prefix rank at most two. For a split inside one block separate the two cases according to which side contains the latent one. Local noise acts by separate linear maps across the cut. Write $V_\gamma(L,T)$ and $K_\gamma(L,T)$ for the respective infima of TV and forward KL from $P_\gamma$ to the hidden output law of independent-commitment policies.

\begin{theorem}[A square-root round barrier]\label{thm:hot}
Let $\gamma=0$ or $L^{-5}$, and let $T/L\to c\in(0,1)$. Choose an integer $q\ge1$ with $2/(q+2)\le c\le2/(q+1)$. Put
\[
  \lambda=\frac{q}{2(c-1/(q+1))},\qquad
  J(c)=\frac12\sum_{j=1}^q\log\frac{2\lambda}{j(j+1)} .
\]
Then
\[
       V_\gamma(L,T)\longrightarrow 1-e^{-J(c)},\qquad
       K_\gamma(L,T)\longrightarrow J(c).
\]
For $T=o(L)$ the respective limits are one and infinity. At $T=L$ both errors vanish. In particular at half the block length the optimal TV tends to $1-1/\sqrt{12}$.
\end{theorem}

\begin{proof}
Let $E$ be the event of exactly one one in every block and $S_\gamma(L,T)$ the greatest probability of producing one valid block under a policy on that block alone. Then
\begin{equation}\label{eq:valid}
              \sup_Q Q(E)=S_\gamma(L,T)^L.
\end{equation}
Indeed the terminal indicator is a product. With a fixed number of rounds remaining, allowed actions form a Cartesian product over blocks, allowing a block to wait. A globally empty round is padding and may be deleted. The last round must fill all remaining positions. Each transition is a product for a fixed action. Backward induction factors the optimal nonnegative continuation value. Additional history and randomized actions cannot improve the pointwise maximum. At $\gamma=0$ any impossible history may be assigned value zero immediately.

\paragraph{Reduction to a scalar recursion.}
Uniformly and independently permuting the labels within each block before running the policy preserves validity and makes the conditional output on $E$ uniform. For $\gamma=0$, testing $E$ and applying binary data processing for KL give lower bounds attained by such a symmetrization. Write $S=S_0(L,T)$. Then
\[
                V_0=1-S^L,\qquad K_0=-L\log S .
\]
This uses the same random relabeling principle as Wu \cite[Section 3]{wu}. We specialize the count recursion there to a quota of one. In one block with no previous hit and $R$ positions left the token probability is $1/R$. A hit permits filling the rest with zeros. Two hits are fatal. With $s(R,t)$ the optimal validity probability at this state, $s(0,t)=0$, $0^0=1$, we obtain
\begin{align}
 s(R,1)&=(1-1/R)^{R-1}, \nonumber\\
 s(R,t)&=\max_{1\le b\le R}
   \left\{\frac bR(1-1/R)^{b-1}+(1-1/R)^b s(R-b,t-1)\right\}
                  \quad (t\ge2). \label{eq:bell}
\end{align}
Waiting at the initial state cannot improve a single-block optimum. Thus $S=s(L,T)$. Along the all-zero path a deterministic optimum has a list of positive batch sizes $b_i$ summing to $L$ in at most $T$ rounds. Conversely every such list can be followed, continuing with the same sizes after a hit.

Write $R_i=L-\sum_{j<i}b_j$. The probability of reaching batch $i$ with no hit satisfies
\[
            A_i=\prod_{j<i}(1-1/R_j)^{b_j}
                         \ge\prod_{j<i}(1-b_j/R_j)=R_i/L .
\]
The events where the first positive batch contains exactly two hits are disjoint. For $2\le b\le R$, $(1-1/R)^{b-2}\ge e^{-1}$. Therefore
\begin{equation}\label{eq:coarse}
       L(1-S)\ge e^{-1}\sum_i\frac{\binom{b_i}2}{R_i}
                           \ge\frac1{2e}(L/T-1).
\end{equation}
This already proves the sublinear-depth assertion at $\gamma=0$.

\paragraph{The limiting allocation.}
For $x\in(0,1]$ and $\lambda>1$ define
\[
 f_\lambda(x)=\min_{j\ge1,\ j\ \rm integer}\left(\frac{j-1}{2x}+\frac{\lambda}j\right),
 \qquad
 b_\lambda(x)=\min\{j\ge1:j(j+1)\ge2\lambda x,\ j\ \rm integer\}.
\]
Consecutive costs differ by $1/(2x)-\lambda/[j(j+1)]$. Thus $b_\lambda$ attains the minimum and $f_\lambda$ extends continuously to zero with value $\lambda$. Put $x_j=j(j+1)/(2\lambda)$, $x_0=0$. For the parameters in the theorem, $x_q\le1\le x_{q+1}$. Integration over the steps gives
\[
 \int_0^1\frac{dx}{b_\lambda(x)}
 =\sum_{j=1}^q\frac{x_j-x_{j-1}}j+\frac{1-x_q}{q+1}=c,\qquad
 \int_0^1\frac{b_\lambda(x)-1}{2x}\,dx
       =\frac12\sum_{j=1}^q\int_{x_j}^1\frac{dx}x=J(c).
\]
Hence $\int_0^1 f_\lambda(x)\,dx=J(c)+\lambda c$. At a shared endpoint the extra logarithm is zero and the two expressions agree. In particular $J$ is continuous on $(0,1)$.

\paragraph{Sharp single-block limit.}
Fix $0<c'<c$ with multiplier $\lambda'$. Use $b_i=b_{\lambda'}(R_i/L)$. These sizes are bounded and equal one for $R_i/L\le1/\lambda'$. The number of batches divided by $L$ is a Riemann sum for $\int_0^1 1/b_{\lambda'}(x)\,dx=c'$, so this schedule fits the cap for large $L$. It cannot end with no hit because its last step is a singleton. For $b_i\ge2$ we have $R_i\ge L/\lambda'$ and
\[
 \log\frac{A_i}{R_i/L}
   =\sum_{j<i}\big[b_j\log(1-1/R_j)-\log(1-b_j/R_j)\big]=O(1/L)
\]
uniformly, by Taylor expansion. The probability of a collision conditional on reaching this batch with no hit is at most $\binom{b_i}2/R_i^2$ by the union bound. Therefore $\limsup L(1-S)\le J(c')$ by the second integral above, using subintervals of length $b_i/L$. Let $c'\uparrow c$.

Conversely the upper bound and \eqref{eq:coarse} imply $\sum_i b_i(b_i-1)/R_i=O(1)$ for an optimal list. Thus $b_i\le1+C\sqrt{R_i}$, the Riemann mesh tends to zero, and for $R_i\ge\sqrt L$ the two-hit probability factor $(1-1/R_i)^{b_i-2}$ for $b_i\ge2$ is uniformly $1-o(1)$. Use the two-hit events again to obtain
\[
 \begin{split}
 L(1-S)&\ge(1-o(1))\sum_{R_i\ge\sqrt L}\frac{\binom{b_i}2}{R_i}\\
 &\ge(1-o(1))\left[
      \sum_{R_i\ge\sqrt L}\frac{b_i}{L} f_\lambda(R_i/L)-\lambda T/L\right].
 \end{split}
\]
The omitted interval has length at most $1/\sqrt L$. Bounded continuity of $f_\lambda$ proves the lower limit $J(c)$. Thus $S^L\to e^{-J(c)}$, as claimed.

\paragraph{Full support.}
Now suppose $\gamma=L^{-5}$. Given $k$ zeros in a still feasible block and $R=L-k\ge1$, the noisy success probability at an unseen position is
\[
       \gamma+(1-2\gamma)\frac{1-\gamma}{R(1-\gamma)+k\gamma}.
\]
This differs from $1/R$ by at most $3\gamma+L\gamma/(1-\gamma)$. If a single one has already appeared, the posterior odds for any specific unseen position to contain the original one versus the observed position are $\gamma/(1-\gamma)$. Its predictive probability is then at most $\gamma+\gamma/(1-\gamma)$. For one block freeze the map from histories and random seeds to batches. Couple this same map under both targets with common seeds and draw uniforms until a divergence or irreversible invalidity. The union bound gives a per-block difference in validity of $O(L^2\gamma)$ uniformly over policies. Taking suprema and using \eqref{eq:valid} gives
\[
        p=P_\gamma(E)\ge1-L^2\gamma,\qquad
        s=S_\gamma(L,T)^L=S^L+O(L^3\gamma).
\]
Testing $E$ gives TV at least $p-s$. Symmetrizing an optimal validity policy gives TV to $P_0$ exactly $1-s$, hence TV to $P_\gamma$ at most $1-s+L^2\gamma$. For KL use binary data processing and $s<p$ eventually, giving the lower bound $\kl(p\|s)$. On $E$ the symmetrized policy contributes $p\log(p/s)$. Off $E$ the contribution is at most $(1-p)n\log(1/\gamma)=o(1)$ because every token outcome has conditional probability at least $\gamma$, so every complete string has output probability at least $\gamma^n$. This proves the finite limits and the sublinear-depth lower bounds. At $T=L$, generate one bit per block per round.
\end{proof}

\section{Numerical checks and counterexamples}\label{sec:experiments}
We check the masked-query interface, evaluate one uniformly selected output after small-pool merges, and compare the commitment limit to its finite recursion. A 64-token study then compares algorithms at specified round and query budgets. These tests use synthetic laws. They give no throughput estimates for language models.

\paragraph{Masked interface.}
The reference implementation \emph{masked.py} constructs masks for every factor of \eqref{eq:score}, removes repeated queries within a round, and submits a list to a finite-distribution oracle. Tests cover balanced and uneven trees, point masses, random probability arrays, and even parity. With 12 parity bits, $k=8$ and seed 112, the five batches contained 12, 8, 24, 105 and 481 distinct queries. These counts depend on the proposals. This checks the interface and accounting only.

\paragraph{A four-token comparison.}
For estimation we pretabulate the exact ratio $P_v/(p\otimes q)$ for every node of a balanced four-leaf tree. The right marginal is strictly positive in each table. Dividing each likelihood column by that marginal leaves the address probabilities unchanged. The product of the four leaf marginals gives an analytic independent baseline. We compare the zero-padded decoder, sampling left addresses with replacement (self-normalized importance sampling, SNIS), and sequential draws restricted to unused left addresses. Both alternatives process a random half of the right proposals. All rules use uniform eligible addresses on a zero total weight.

The first two laws are binary two-state hidden Markov models. In order, the initial probability of state 1, transition probabilities $0\to1$ and $1\to0$, and emission probabilities of 1 in the two states are
\[
  (.44,.06,.08,.09,.84),\qquad (.02,.002,.098,.001,.998).
\]
The other two have mass $(1+\theta(-1)^{\sum x_i})/16$ for $\theta=.98$ and $1$. Each of the four leaf pools has $N$ proposals, giving $N/4$ root entries. For each setting we average root histograms over 32,768 independent trees and compute TV to the known target. This plug-in statistic has an upward sampling bias. The independent unit is the tree. Within a tree the outputs may be dependent.

\begin{table}[ht]
\centering
\caption{One-root TV with 32 proposals per leaf. Split is TV between the two half-run histograms for our rule. It indicates sampling noise and is not a confidence bound.}\label{tab:four}
\small
\begin{tabular}{lrrrrr}
\toprule
Law & Independent & Ours & SNIS & Sequential & Split\\
\midrule
HMM & .37476 & .01367 & .01879 & .02451 & .00369\\
Rare HMM & .07192 & .02143 & .01866 & .02122 & .00169\\
Noisy parity & .49000 & .00553 & .00345 & .01395 & .00349\\
Even parity & .50000 & .00332 & .00300 & .01201 & .00354\\
\bottomrule
\end{tabular}
\end{table}

On even parity the errors are $.24881$, $.07747$, $.01575$ and $.00332$ at $N=4,8,16,32$, respectively. The last error is on the scale of histogram noise. At equal pool sizes Table~\ref{tab:four} gives a mixed comparison. Moreover, the alternatives use only half as many weight lookups for the same number of outputs. Compare our rule at $N=4,8,16$ with SNIS at $2N$. Both use $9N$ table lookups and 16 leaf draws per root entry, amortized over all outputs. SNIS has twice the pool capacity and returns twice as many entries per run. Its plug-in error is lower in all twelve comparisons, for example $.01879$ against $.02866$ on the first HMM at $N=16$. We cannot infer statistical dominance or equal latency from this calculation. In particular it shows no evidence for a general work advantage of the distinct-address rule.

\paragraph{A rare-event failure.}
In a separate two-bit example let the joint law be a perfect copy of a $\Bern(p)$ bit with probability $1-\eta$, and independent $\Bern(p)$ bits otherwise. We sum the occupancy chain numerically over both class counts and occupied counts, eliminating Monte Carlo error. At $p=.5,\eta=.2,N=64$ the one-output TV errors are $.002929$ for our rule, $.002320$ for SNIS and $.004786$ for sequential selection. Sampling a full permutation with mass proportional to the product of its edge likelihood ratios gives $.022435$.

At $p=.001,\eta=.0001,N=64$ our TV error is only $.000938$. Yet the target probability of $(1,1)$ is $.0009999001$ and the output probability is $.00009425$, about $9.4\%$ of the target. Mutual information falls from $.007905$ to $.000651$ nats. A small absolute TV error can coexist with a large relative error on a meaningful event.

\paragraph{The sparse-block limit.}
Table~\ref{tab:bellman} uses the floating-point Bellman recursion for $\gamma=0$, never simulating a policy. It agrees with direct rational arithmetic through $L=20$ to $10^{-14}$ and with the full unpruned array through 160. To prune actions one may bound the probability of at least two hits in a batch of size $b\ge2$ below by $\binom b2/(eR^2)$ using the probability of exactly two. A feasible action gives an upper bound on optimal failure. Actions whose lower bound exceeds this upper bound can be omitted.
\begin{table}[ht]
\centering
\caption{Best hidden independent-commitment policy with $T=L/2$, on $L$ blocks of size $L$. The limit is $(\log\sqrt{12},1-1/\sqrt{12})$ for (KL, TV).}\label{tab:bellman}
\small
\begin{tabular}{lrrrrrr}
\toprule
$L$ & 8 & 32 & 128 & 512 & 2048 & Limit\\
\midrule
Forward KL & .956042 & 1.177823 & 1.226177 & 1.238378 & 1.241434 & 1.242453\\
TV & .615589 & .692052 & .706588 & .710146 & .711030 & .711325\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Sixty-four tokens at a fixed round budget}\label{sec:sixtyfour}
Our primary example is the rank-two sparse law in Section~\ref{sec:hot} with $L=8$. Each of eight independent blocks contains a single uniformly placed one. We compare TV for \emph{one} uniformly selected output, with all randomness integrated out. The raw law keeps the original positions. A second version independently shuffles positions within each block after generation, using symmetry of the target.

\paragraph{Round and query accounting.}
There are six levels of merges. Querying the leaf marginals first gives seven batches. For binary tokens one can also submit the two possible left-bit contexts for each of the 32 bottom merges together with the 64 unconditional queries. This costs 128 single-site requests in the first batch. Draw the leaves and perform that merge locally, then use five further batches. Prefetching leaves the output law unchanged.

At a level with input width $N$ and $J$ scored right proposals per node, there are 32 right positions in total. The nominal cost is $32NJ$. Distinct retention uses $J=N$, while halving SNIS and sequential selection among unused addresses use $J=N/2$ in random order. The latter restricts each new choice using the preceding choices after the scores arrive. Fixed-width SNIS processes all $N$ right proposals and samples left addresses with replacement. All methods use a uniform draw among eligible indices on zero total weight.

The all-pairs control samples both indices jointly with replacement, drawing $N$ pairs from the $N^2$ candidates. Inside each block the weights are $B_x(y)/q(y)$ on the product support and zero off it. We charge $32(N^2+2N)$ queries per level, including marginal chains for both children. At cuts joining independent complete blocks we use the known independence and sample two independent uniform indices, including null candidates. We still charge the full matrix and marginal queries. The comparison uses an oracle version of pair resampling in particle methods \cite{dsmc,lindsten}. It does not implement their entire algorithms.

Table~\ref{tab:sixtyfour} adds the leaf cost and, for prefetching, replaces the bottom-level cost by 64 conditional requests. Counts include all proposals, even when we use just one of several root entries, and allow no further reuse. These are feasible schedules. The simulator uses symmetry to avoid executing all queries. The counts therefore measure neither CPU time nor distinct calls after caching.

\begin{table}[!ht]
\centering
\caption{TV on eight sparse blocks. The query columns give six batches with prefetching and seven without it. The pruned row uses three and four, respectively. The raw intervals have simultaneous 95\% coverage over all nine methods before rounding. The last column shows the plug-in estimate after shuffling positions.}\label{tab:sixtyfour}
\small\setlength{\tabcolsep}{4.4pt}
\begin{tabular}{lrrrcr}
\toprule
Method & Prefetch & Standard & Raw TV & Raw interval & Shuffled\\
\midrule
Distinct, 64 & 43,776 & 174,784 & $.07142$ & $[.06929,.07392]$ & $.07142$\\
SNIS, halve 64 & 21,952 & 87,424 & $.02298$ & $[.01367,.03275]$ & $.00142$\\
Unused, halve 64 & 21,952 & 87,424 & $.11387$ & $[.11020,.11777]$ & $.11387$\\
SNIS, fixed 16 & 41,088 & 49,216 & $.06907$ & $[.05893,.07926]$ & $.00894$\\
All pairs, fixed 15 & 40,928 & 49,024 & $.00424$ & $[.00052,.01414]$ & $.00082$\\
SNIS, fixed 30 & 144,128 & 172,864 & $.03221$ & $[.02252,.04201]$ & $.000032$\\
All pairs, fixed 29 & 143,968 & 172,672 & $.00236$ & $[0,.01203]$ & $0^{\dagger}$\\
SNIS, halve 128 & 87,424 & 349,504 & $.01116$ & $[.00297,.02054]$ & $.000016$\\
\midrule
Distinct, pruned 32 & 10,368 & 43,072 & $.18795$ & $[.18351,.19245]$ & $.18795$\\
\bottomrule
\end{tabular}

\smallskip
\begin{minipage}{.94\linewidth}\footnotesize
$^\dagger$ No invalid block was observed. The simultaneous shuffled-TV upper limit is below $.000095$. The raw TV can still be positive because locations can be biased.
\end{minipage}
\end{table}

\paragraph{What the comparison establishes.}
For six batches \eqref{eq:bell} gives one-block validity $2219/2304$ and optimal hidden commitment TV $1-(2219/2304)^8\simeq.25972$. For seven batches the one-block validity is $63/64$, giving TV $.11837$. The policies need only 64 token requests in total. Distinct retention achieves an estimated $.07142$ at a much higher query cost. At six batches, fixed widths 16 for SNIS and 15 for all pairs fit the distinct budget. The all-pairs estimate is $.00424$ at 40,928 queries versus 43,776 for retention. The corresponding seven-batch widths are 30 and 29. The larger halving SNIS run starts with 128 proposals per leaf and returns two root entries, at about twice the run cost of the 64-proposal SNIS rule. The evidence supports using richer operations than independent commitments. It argues against a general advantage for retaining distinct addresses.

A literal tree that halves 32 proposals six times cannot supply a root entry. The pruned comparison stops at the known boundaries of the eight independent blocks and concatenates independent uniform block entries. The optimal three- and four-batch commitment errors are $.76162$ and $.61559$. An unrestricted sampler given those boundaries can instead query every binary prefix within each block in a single batch. The chain rule then samples exactly, with $8(2^8-1)=2{,}040$ queries. This method works for arbitrary independent eight-bit blocks but costs exponentially many queries in the block length. If the sparse law itself is known, simply drawing one uniform location per block suffices. The lower bound in Section~\ref{sec:lower} restricts the permitted draws even for policies with full knowledge.

\paragraph{Computing the output law.}
For each of three laws and nine methods we simulated 500,000 independent block subtrees, taking one uniform entry from each. Entries drawn from one pool are never counted as independent trials. With $c$ hits among $k$ bits in a sparse block, the next hit probability is $1/(8-k)$ if $c=0$ and zero otherwise, including impossible local histories. Other blocks keep their own predictions. The code multiplies the single-bit probabilities in \eqref{eq:score}, groups equal likelihoods by the two hit counts while preserving address multiplicity, and checks the products over every ordered continuation at each small cut.

At cuts above a complete block the address choices are independent of fragment values. Each column is constant across the left addresses, with a uniform fallback on null columns. Conditional on being genuine, a uniform parent entry therefore has the product law of two independent uniform child entries. For distinct retention, let $D$ count occupied addresses after $N$ uniform draws among $N$ indices and set $a(N)=\E\min(2D/N,1)$. A uniform parent output is replaced by all zeros with probability $1-a(N)$. The occupancy recursion adds an address with probability $1-j/N$ when $j$ have been seen. Computing it with rational arithmetic gives the probability of avoiding upper-level padding on all required branches,
\[
 A=a(8)^4a(4)^2a(2)\simeq.9647049328 .
\]
Such padding invalidates the sparse word, forcing TV at least $1-A\simeq.03530$ even if every block were perfect. Set $A=1$ for the other methods. A separate NumPy check that builds the full 64-bit likelihood matrices gave 1,913 valid words in 2,048 distinct trees, 2,043 for halving SNIS at width 64 and 2,048 for each of fixed-width SNIS at 30 and all pairs at 29. These checks are separate from the estimates.

\paragraph{Raw TV and simultaneous intervals.}
Let $s$ be the probability of one hit in a uniform block output and $r_i$ its conditional location probabilities. Each valid word of eight locations has mass $As^8\prod_{b=1}^8 r_{i_b}$. The target has mass $8^{-8}$ there and zero elsewhere. Grouping by the 6,435 location histograms yields
\[
 \TV=1-\sum_{\substack{c_1+\cdots+c_8=8\\c_i\ge0}}
 \frac{8!}{\prod_i c_i!}\min\left\{8^{-8},As^8\prod_i r_i^{c_i}\right\}.
\]
Shuffling makes this $1-As^8$. Using the shuffled formula alone would understate some raw errors substantially, particularly for SNIS. The table uses plug-in point estimates, which can be biased.

Allocate error probability $.05/9$ to each method. Spend half on a two-sided exact binomial interval for $s$ and the rest equally on two-sided exact binomial intervals for the $r$-mass of each of the 254 nonempty proper subsets. Conditional on the valid count, the locations are multinomial. For each subset size use the largest observed count. Monotonicity of the binomial limits bounds the ordered population partial sums on the simultaneous event. Adjoin endpoints zero and one to each bound sequence and take its least concave majorant. Both majorants still enclose the true partial sums because those sums are concave. Their successive differences give a lower and upper vector in majorization order. With no valid observations use the uniform and point-mass vectors.

A doubly stochastic map takes the more concentrated vector to the less concentrated one. Its eighth tensor power preserves the uniform distribution and contracts the absolute difference of finite measures, including the subprobability with total mass $As^8$. Thus TV increases with concentration and decreases with $s$. Evaluating opposite endpoints of the two bounds gives the raw intervals. For the shuffled sparse family only the binomial intervals for $s$ are needed. Each family of nine intervals here and below has separate 95\% simultaneous coverage for Monte Carlo sampling under the specified simulator. These guarantees exclude numerical and modeling errors.

\paragraph{Full-support check.}
With $\gamma=8^{-5}$ the probability of validity under the flipped target is
\[
 p=\big[(1-\gamma)^8+7\gamma^2(1-\gamma)^6\big]^8\simeq.99804880 .
\]
Put $w=(1-\gamma)/\gamma$. With $k$ revealed and $c$ hits the next-bit probability is
$\gamma+(1-2\gamma)/(8-k+cw+(k-c)/w)$.
For each remaining horizon we maximize validity over all batch sizes from zero to the number unfilled, using binomial transitions and zero value for unfinished states at the deadline. Two hits are fatal for validity. The product argument in \eqref{eq:valid} applies. At zero noise this rational recursion agrees with \eqref{eq:bell} at every horizon from one to eight.

After relabeling, a law of validity $q$ has TV between $|p-q|$ and $1-\min(p,q)$ by testing validity and counting the common mass there. For the best commitment policy use $(p-\sup q)_+$ for the lower bound. At eight rounds exact serial draws within each block have zero error even though the maximum validity slightly exceeds $p$. The first two rows of Table~\ref{tab:noisy} are deterministic bounds. The others propagate simultaneous binomial intervals on the block success probabilities. They concern shuffled laws only.

\begin{table}[!ht]
\centering
\caption{TV bounds for the full-support law after label shuffling. The sampler rows show selected members of a simultaneous family of nine.}\label{tab:noisy}
\small
\begin{tabular}{lc}
\toprule
Method & TV bounds\\
\midrule
Best independent commitments, six batches & $[.25913,.26108]$\\
Best independent commitments, seven batches & $[.11810,.12005]$\\
Distinct, 64 & $[.06960,.07570]$\\
SNIS, halve 64 & $[.00088,.00415]$\\
All pairs, fixed 15 & $[.00004,.00312]$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Weak signs as a negative control.}
At $n=64$ Section~\ref{sec:weak} specifies 16 blocks of four signs with $u=1/16$. One commitment per block per round is already exact in four rounds, precluding a six-round separation. We shuffle positions within blocks and permute the blocks. The histogram of the 16 block hit counts then determines the symmetrized law. At each upper merge convolve the two child histograms with probability $a(N)$ for distinct retention and otherwise insert the all-zero outcome. For the other rules simply convolve. The distinct tree gives TV $.03981$ with interval $[.02134,.05828]$, versus $.00288$ with $[0,.02135]$ for halving SNIS at width 64. The target expected squared block sum is $4.046875$ versus $4.23021$ under retention. Padding accounts for an upward contribution.

For completeness, let $x_i$ be estimated block count probabilities and $[l_i,u_i]$ their exact binomial intervals for $0\le i\le4$, each at failure probability $.05/(9\cdot5)$. Set
\[
 H_0^2=\tfrac12\sum_i\max_{z\in\{l_i,u_i\}}(\sqrt{x_i}-\sqrt z)^2.
\]
The one-block Hellinger affinity is at least $(1-H_0^2)_+$. Affinities multiply on 16 independent inputs. The upper merges and permutations contract TV, so a radius $\sqrt{1-(1-H_0^2)_+^{32}}$ around the plug-in TV suffices, clipped to $[0,1]$.

\section{Related work and scope}
\paragraph{Conditional sampling.}
Anari, Gao and Rubinstein \cite{anari} analyze general sampling through counting oracles. Anari et al.\ \cite{auto} reduce adaptive depth via autospeculation. Kawata, Hayakawa and Suzuki \cite{forest} exploit hidden forest structure using counterfactual probes. Our upper bound also uses assignments that need never appear in the final sample. Its structural input is a tree of low-dependence splits, which need not be conditional independences. Our lower bounds apply only to the commitment model of Section~\ref{sec:lower}.

Wu and Cai \cite{learn} study statistical learning of latent structure by masked diffusion models. Learning a hidden Markov model or a low-rank sequence distribution from conditional samples is also a different oracle task \cite{hmm,lm}. In particular an oracle that samples a whole suffix can already sample from the target with the empty prefix. Kim and Sung \cite{kim} model a joint distribution explicitly with a tensor train. Here the rank condition is a property of the unknown law. Our algorithm has no tensor cores. An accurate joint predictor, when available, could have a considerable computational advantage.

\paragraph{Particle methods and channel simulation.}
Divide-and-conquer sequential Monte Carlo and tree-based particle smoothers already merge particle sets hierarchically \cite{lindsten,ding}. Corenflos, Chopin and S\"arkk\"a \cite{dsmc} give a parallel-in-time construction with quadratic pair operations and an analysis involving bounds on normalized weights. Backward simulation and stitching also use normalized weights to select a predecessor \cite{dau,duffield}. In information theory, the likelihood encoder uses a channel posterior in a reversed sampling experiment \cite{cuff,song}. We build on these ideas with a rule for retaining distinct ancestors and a bound on errors in a list under a coupling to independent entries. Controlling repeated applications from single-token predictions yields a finite query bound independent of the largest likelihood ratio.

\paragraph{Comparison with full-product resampling.}
A companion study \cite{adaptive} analyzes a width-$K$ sampler drawing jointly from all $K^2$ candidate pairs with replacement, using the ratio of joint to marginal probabilities. For interval subtrees under prefix rank $r$ it bounds both forward KL and TV for one output by $(2n-2)(r-1)/K$ with exact predictions. Prefix rank controls the relation between a fragment and its past. It implies the sibling rank condition by marginalization, whereas our hypothesis only concerns the two children after all exterior positions are marginalized.

For example, take $m$ successive nodes along a path in a balanced interval tree. Choose a prefix cut inside the deepest node with at least $m$ leaves on each side inside that node. At each of the $m-1$ ancestors on the path choose one leaf in its off-path child and a fresh leaf across the cut in the deepest node. Assign one independent fair bit per pair, copied to both leaves, and independent bits elsewhere. At most one pair splits at any sibling join, so the sibling ranks are at most two. The prefix cut reveals all $m-1$ copied bits across it and has rank $2^{m-1}$. The all-pairs control in Table~\ref{tab:sixtyfour} uses weights related to the companion algorithm with explicit null-candidate conventions. The distinct-address analysis instead controls a pool by comparison to independent entries and admits average prediction error.

\paragraph{Commitment policies.}
Wen et al.\ \cite{wen} analyze deterministic adaptive policies, including one-hot distributions. Randomization can substantially alter the law after mixing \cite{li,wu}. Wu's fixed-count analysis and the count recursion in Section~\ref{sec:hot} are especially close. The sparse limit here treats a vanishing quota fraction replicated across blocks, including hidden adaptive schedules under a hard cap. Tyagi \cite{tyagi} studies forward KL for hidden schedules on critical Gaussian broadcast trees. Our weak-sign bound uses a statistic of bounded-alphabet final outputs.

\section{Discussion}
Two obstacles matter for applications. The coefficient $12^h$ amplifies small prediction errors. Even with exact predictions, on a perfect balanced tree the sufficient root size grows as $n^{\log_2 72}$ at fixed $R,\epsilon$. Accounting for the larger pools at greater depth lowers the sufficient query exponent from about $17.34$ to $15.34$, which remains prohibitive. Can successive merges avoid geometric error amplification while preserving a useful number of outputs? Furthermore, even a perfectly implemented tree need not expose low-rank splits in a language model. Fitting the oracle on the masks in \eqref{eq:loss} would control one term, while estimating the covering error of the chosen cuts is a separate statistical problem. A practical comparison should include both per-column and joint resampling with replacement under the same work budget. The strong all-pairs result and the one-batch prefix control caution against reading the commitment separation as evidence for a particular retention rule.

The separation answers a narrower algorithmic question. Single-site predictions can coordinate entire blocks by comparing completed candidates. Independent commitments can leave detectable errors even when every single prediction is nearly fair. Establishing how few evaluations are needed to exploit that difference is open.

\end{document}